\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,longtable,microtype,xcolor}
\usepackage[margin=27mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\vp}{v_p}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\conv}{\operatorname{conv}}

\title{Quadratic supercongruences for products of signed polynomials with rigid exponent supports}
\author{Yu Masumoto\\\small ORCID: \href{https://orcid.org/0009-0009-2981-0852}{0009-0009-2981-0852}}
\date{4 January 2027 \quad\textbullet\quad AI-assisted preprint}
\begin{document}
\maketitle
\begin{abstract}
Let \(f_i\) be integral multivariate polynomials with coefficients in
\(\{0,\pm1\}\), let \(m_i\) be nonnegative integers and put
\(B_N=[x^{Nb}]\prod_i f_i(x)^{Nm_i}\).
We prove \(B_{p^r}\equiv B_{p^{r-1}}\pmod{p^{2r}}\) for every odd prime \(p\) and \(r\ge1\), provided the exponent support of each factor has no nonconstant integral average of \(p^j\) elements for \(1\le j\le r\).
At \(p=2\) the modulus is \(2^{2r-1}\), with an unsigned comparison modulo \(4\) at the first step.
The hypothesis holds for arbitrary signed multiaffine factors and for their factorwise dilations by integers prime to \(p\).
The result extends the fixed four-factor congruence of Zheng and gives a uniform quadratic answer to Gorodetsky's shifted-coefficient question for at least one displayed representation of thirteen of his fifteen sporadic Ap\'ery-like sequences at odd primes.
Explicit examples prohibit uniform cubic precision and show the necessity of the binary loss.
The general coefficient statements, including the prime two, have been checked in Lean; the geometric criterion and applications to the published Laurent representations are given as ordinary mathematical deductions.
\end{abstract}

\section{Introduction}
A basic Gauss congruence compares coefficients with indices multiplied by successive powers of a prime. The extra power of the modulus in a supercongruence is often far more difficult to explain. For example, Mellit and Vlasenko \cite[Theorem 1]{MV} establish Dwork congruences for constant terms of Laurent polynomial powers under a condition on the interior lattice points of the Newton polytope. Straub \cite[Theorem 3.2]{Straub} proves quadratic and cubic congruences for a particular family of multivariate rational functions. Beukers, Houben and Straub \cite{BHS} investigate ordinary Gauss congruences for Laurent coefficients; the higher-order Cartier framework of Beukers and Vlasenko \cite{BV} requires its own additional hypotheses.

Here the condition is imposed separately on the support of each factor rather than on the full Newton polytope of the product. This lets us control all coefficient directions, not just a central diagonal. We make the obstruction to a single carry explicit and geometric. The multinomial scaling step is elementary; it also handles the prime two.

The closest methodological precedent is Zheng \cite[Theorem 1.1, Lemmas 3.1 and 4.1]{Zheng}, whose December 2026 preprint proves the quadratic congruence for four fixed signed bivariate factors with support \(\{0,1\}^2\). Both the two-carry residue argument and the split into primitive and divisible arrays already appear there. The present theorem subsumes that coefficient statement for odd primes. Pineda Montoya \cite[Theorem B]{PinedaLinear} treats products of signed linear forms with independent margins, obtaining stronger cubic precision for \(p\ge5\), and variants for 2 and 3. Our contribution is the extension to nonlinear, factorwise rigid supports, the binary result, and a general kernel-checked coefficient theorem, not a new proof principle or a new solution of the linear cases. In related work \cite[Proposition 3.1 and Theorem D]{PinedaDefect}, Pineda Montoya studies Frobenius defects of constant terms using a vertex condition on one Laurent polynomial with a possible exceptional lattice point at the origin. That is a different geometric hypothesis and comparison.

Gorodetsky \cite[Proposition 3.3, Section 6, question 4]{Gor} gives factored Laurent representations of sporadic Ap\'ery-like sequences and asks for congruences at shifted coefficient indices, not only constant terms. Section \ref{sec:applications} supplies a direct application of our theorem to thirteen sequence rows of that table, using one representation per row. Several special cases are known; no claim of priority for the individual scalar congruences is made.

\section{Statement and scope}
We use \(\N=\{0,1,2,\ldots\}\). If \(b=(b_1,\ldots,b_d)\) is an exponent vector, \(x^b\) denotes the corresponding monomial. For a Laurent polynomial, coefficients at arbitrary integer exponents have their usual meaning; an absent monomial has coefficient zero.

\begin{definition}
Let \(S\subset\Z^d\) be finite and \(q\) a positive integer.
Call \(S\) \emph{\(q\)-mean-rigid} if, for all nonnegative integers \(c_s\) indexed by \(S\),
\[
 \sum_{s\in S}c_s=q,\qquad \sum_{s\in S}c_ss\in q\Z^d
 \quad\Longrightarrow\quad c_s=q\text{ for some }s\in S.
\]
Equivalently, an integral mean of \(q\) elements of \(S\), with repetition, must be constant. Empty supports satisfy this condition vacuously.
\end{definition}

\begin{theorem}[Coefficient congruence]\label{thm:main}
Let \(p\) be prime, \(r\ge1\), and let \(f_i=\sum_{s\in S_i}\epsilon_{i,s}x^s\) be finitely many Laurent polynomials with \(\epsilon_{i,s}\in\{0,\pm1\}\). The finite sets \(S_i\subset\Z^d\) are assumed \(p^j\)-mean-rigid for \(1\le j\le r\).
For \(m_i\in\N\), \(b\in\Z^d\), define
\[
 B_N=[x^{Nb}]\prod_i f_i^{Nm_i},\qquad
 U_1=[x^b]\prod_i
 \left(\sum_{s\in S_i}|\epsilon_{i,s}|x^s\right)^{m_i}.
\]
Then
\begin{align}
 B_{p^r}&\equiv B_{p^{r-1}}\pmod{p^{2r}}, &&p\text{ odd}, \label{eq:odd}\\
 B_{2^r}&\equiv B_{2^{r-1}}\pmod{2^{2r-1}}, &&p=2. \label{eq:two}
\end{align}
At \(p=2,r=1\), one also has \(B_2\equiv U_1\pmod4\).
In particular, if all coefficients are nonnegative, the first binary comparison holds modulo \(4\).
\end{theorem}

\begin{corollary}[Multiaffine factors]\label{cor:cube}
In Theorem \ref{thm:main}, the rigidity assumptions hold whenever each \(S_i\) is contained in a translate of \(h_i\{0,1\}^d\) with \(h_i\) a positive integer prime to \(p\).
\end{corollary}
\begin{proof}
Translation preserves integrality of a mean. Multiplication by \(h_i\) can be cancelled modulo each \(p^j\), since \(h_i\) is a unit. For a multiset of \(q\) Boolean vectors whose sum is divisible by \(q\) in each coordinate, every coordinate sum is either \(0\) or \(q\). Thus all selected vectors agree in every coordinate.
\end{proof}

The powers \(m_i\) vary independently: applying a common dilation to indices does not impose equality of the powers or of the output coordinates. We may replace \(f_i^{Nm_i}\) by \(m_i\) separately indexed copies of \(f_i^N\). If there are no factors with positive power, the coefficient is \(1\) for \(b=0\) and \(0\) otherwise, so all statements are immediate. In what follows, we use this replication to work with row sums \(N\). For Laurent exponents all calculations involving exponents are in \(\Z^d\). Alternatively, translating each support by a suitable integer vector makes it nonnegative; the target \(b\) is translated by the corresponding sum weighted by \(m_i\). If the translated target has a negative coordinate, both ordinary polynomial coefficients vanish.

\section{A valuation lemma: why two carries occur}
For a fixed \(N\), expand the product by the multinomial theorem. A profile \(c=(c_{i,s})\) consists of nonnegative integers satisfying
\begin{equation}\label{eq:profile}
 \sum_{s\in S_i}c_{i,s}=N\quad\text{for each }i,\qquad
 \sum_{i,s}c_{i,s}s=Nb.
\end{equation}
Its weight is
\[
 \omega(c)=\sigma(c)W(c),\qquad
 \sigma(c)=\prod_{i,s}\epsilon_{i,s}^{c_{i,s}},\qquad
 W(c)=\prod_i\binom{N}{(c_{i,s})_{s\in S_i}}.
\]
Use \(0^0=1\). Thus \(B_N=\sum_c\omega(c)\).
If an empty row occurs with positive row sum there are no profiles; consequently the coefficient is zero. We can restrict the proof to nonempty rows.

\begin{lemma}[Two carries]\label{lem:carries}
Suppose \(p^k\mid N\), \(k\ge0\), and \(c\) satisfies \eqref{eq:profile}.
Assume every \(S_i\) is \(p^j\)-mean-rigid for \(1\le j\le k\).
If at least one \(c_{i,s}\) is not divisible by \(p\), then \(\vp(W(c))\ge2k\).
\end{lemma}
\begin{proof}
For \(q=p^j\), \(1\le j\le k\), let \(u_{i,s}\in[0,q-1]\) be the residues of \(c_{i,s}\) modulo \(q\).
Each row sum of \(u\) is a multiple of \(q\), and \(\sum_{i,s}u_{i,s}s\in q\Z^d\).
At least one residue is positive. If \(\sum u_{i,s}=q\), exactly one row has positive mass. Its integral mean would force a residue equal to \(q\) by rigidity, a contradiction. Hence
\[
 T_j:=q^{-1}\sum_{i,s}u_{i,s}\ge2.
\]
Legendre's formula expresses the valuation of the multinomial weight as
\[
 \vp(W(c))
 =\sum_{j\ge1}\sum_i\left(\left\lfloor\frac{N}{p^j}\right\rfloor
 -\sum_s\left\lfloor\frac{c_{i,s}}{p^j}\right\rfloor\right).
\]
For \(j\le k\), the inner sum is \(T_j\); for \(j>k\) it is nonnegative by the row sums. Summing proves the lemma.
\end{proof}
This isolates the only support-dependent step; it includes Zheng's two-column-balance argument \cite[Lemma 3.1]{Zheng} as a special case.

\section{Elementary scaling of multinomial weights}
The following argument needs no estimate for harmonic sums. It gives the quadratic precision needed here, though the sharper classical Jacobsthal--Kazandzidis congruences can give more for particular supports.

For an integer \(n\ge0\) put \(F_p(n)=\prod_{1\le u\le n,\ p\nmid u}u\) in \(\Z_p^\times\). If \(p\mid H\), write the product of units in the block \(Ht+1,\ldots,Ht+H\) as \(P_t\).
\begin{lemma}[Block precision]\label{lem:block}
If \(H=p^{d+1}\) for \(d\ge0\), then for all \(t\ge0\),
\[
 P_t\equiv P_0\pmod{p^{2(d+1)}}
\]
when \(p\) is odd or \(p=2,d\ge1\). When \(p=2,d=0\), the same assertion holds modulo 2.
\end{lemma}
\begin{proof}
In the eligible cases the unit residues \(1\le u<H\) pair without fixed points as \(u,H-u\) (when \(H\ge4\) is a power of two, \(H/2\) is not a unit). The two terms in a pair satisfy
\[
 (Ht+u)(Ht+H-u)
 =u(H-u)+H^2(t^2+t).
\]
Products give the result. In the remaining case the single unit in each block is odd.
\end{proof}

\begin{lemma}[Scaling a profile]\label{lem:scaling}
For a row of nonnegative integers \(a_s\) with sum \(M\),
\[
 \frac{\binom{pM}{(pa_s)}}{\binom M{(a_s)}}
 =\frac{F_p(pM)}{\prod_s F_p(pa_s)}.
\]
If every \(a_s\) is divisible by \(p^d\), this quotient is congruent to one modulo \(p^{2(d+1)}\) for odd \(p\) or \(d\ge1\). At \(p=2,d=0\) it is one modulo 2. Scaling does not change the valuation of the multinomial coefficient.
\end{lemma}
\begin{proof}
Separate the multiples of \(p\) from the factorial identity: \((pn)!=p^nn! F_p(pn)\).
All powers of \(p\) and smaller factorials cancel in the quotient. Put \(H=p^{d+1}\). By Lemma \ref{lem:block}, for each positive or zero multiple \(Hk\), \(F_p(Hk)\equiv P_0^k\) with the stated modulus. The row sum gives equal powers of the unit \(P_0\) in numerator and denominator. The quotient is a \(p\)-adic unit, giving also the valuation assertion. The argument can be multiplied over any finite set of rows.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}
Split the profiles for \(N=p^r\) into those not wholly divisible by \(p\), and those wholly divisible by \(p\).
By Lemma \ref{lem:carries}, every term in the first sector is divisible by \(p^{2r}\), even when its sign is zero.
Division by \(p\) gives a bijection from the second sector to the profiles for \(M=p^{r-1}\), since it preserves all balances \eqref{eq:profile}.

For any lower profile \(a\), put \(d=\min_{i,s}v_p(a_{i,s})\), with \(v_p(0)=+\infty\).
There is at least one positive row sum, so \(d\le r-1\). The reduced profile \(a/p^d\) has row sums \(p^{r-1-d}\), the appropriately scaled exponent balance, and a unit entry.
By Lemmas \ref{lem:carries}, \ref{lem:scaling},
\[
 \vp(W(a))\ge 2(r-1-d),\qquad
 \vp\!\left(\frac{W(pa)}{W(a)}-1\right)\ge
 \begin{cases}
 2(d+1),&p\text{ odd or }d\ge1,\\
 1,&p=2,\ d=0 .
 \end{cases}
\]
If the quotient is exactly one the valuation of the difference is interpreted as infinity. It follows that \(W(pa)-W(a)\) is divisible by \(p^{2r}\) when \(p\) is odd and by \(2^{2r-1}\) when \(p=2\).

For odd \(p\), the signs satisfy \(\sigma(pa)=\sigma(a)\) since positive exponents of \(0\) give zero and odd scaling preserves parity. This proves \eqref{eq:odd} by summation.
For \(p=2\), if all entries of \(a\) are even, the signs are again identical. Otherwise \(d=0\), the lower weight has valuation at least \(2(r-1)\), and the signs agree modulo 2. In the identity
\[
 \omega(2a)-\omega(a)
 =\sigma(2a)(W(2a)-W(a))+(\sigma(2a)-\sigma(a))W(a),
\]
both terms are divisible by \(2^{2r-1}\). This proves \eqref{eq:two}.

Finally, at \(r=1,p=2\), each profile at the lower scale has exactly one selected entry per row and multinomial weight one. Doubling it gives weight one again and its sign becomes the product of the absolute coefficients. The primitive upper profiles vanish modulo \(4\) by Lemma \ref{lem:carries}, proving the last claim. All proofs use finite sums and elementary divisibility.

\section{A finite geometric criterion}\label{sec:geometry}
For \(P=\conv(S)\), the hypothesis in Theorem \ref{thm:main} holds for all primes and heights if each lattice point of \(P\) is a vertex: a vertex cannot be a convex combination of distinct points of \(P\).
This condition may be relaxed at a specific prime.

\begin{proposition}\label{prop:lattice}
Let \(S\) be a nonempty finite subset of \(\Z^d\). For each nonvertex lattice point \(v\in \conv(S)\), let \(F\) be its minimal face in \(\conv(S)\), choose \(w\in S\cap F\), and let \(L_F\) be the integer lattice generated by the differences \(s-w\), \(s\in S\cap F\).
Then \(S\) is \(p^j\)-mean-rigid for all \(j\ge1\) if and only if for every such \(v\),
\[
 v-w\notin L_F[1/p].
\]
Here \(L_F[1/p]=\{p^{-k}\ell:k\in\N,\ \ell\in L_F\}\).
\end{proposition}
\begin{proof}
Every convex representation of \(v\) uses points in \(F\): a supporting hyperplane containing \(F\) forces this for a proper face, or one can apply the defining face property. A nonconstant mean has nonvertex value. Thus a nonconstant integral mean of \(p^j\) points yields \(v-w\in L_F[1/p]\).
Conversely suppose membership holds. There is an affine combination of the points of \(S\cap F\) with coefficients in \(\Z[1/p]\) representing \(v\), obtained from the difference representation with the coefficient of \(w\) adjusted so that the sum is one. This combination need not be positive.
Since \(v\) is in the relative interior of \(F\), it is also a convex combination with strictly positive real coefficients on all points of \(S\cap F\). Indeed, let \(a\) be their average; moving a sufficiently small distance from \(v\) in the direction \(v-a\) stays in \(F\), giving such a combination using a small positive multiple of \(a\).
The real kernel of the integer matrix whose columns are \((1,s)\), \(s\in S\cap F\), has a real basis of integer vectors by rational row reduction and clearing denominators. Hence the affine solution over \(\Z[1/p]\) can be made arbitrarily close to the positive real solution by \(\Z[1/p]\)-linear adjustments along these integer kernel vectors. Choose one with all coefficients positive. Clearing a common power of \(p\) in the denominator produces a nonconstant integral mean. Positivity and the fact that \(v\) is not a vertex ensure it is not constant.
\end{proof}
There are finitely many lattice points in \(P\). Thus, given \(S\) and \(p\), one can decide all-height rigidity by computing faces and lattice membership (for example via Smith normal form). This is a test for the sufficient hypothesis, not a claim that rigidity is necessary for congruences after cancellations.

\begin{example}
The support \(\{(0,0),(1,0),(2,3)\}\) of \(1+x+x^2y^3\) is rigid at every prime other than 3: the determinant of the two nonzero exponent vectors is 3, so divisibility of their weighted sum by \(p^j\) implies the corresponding two weights are divisible by \(p^j\). At \(p=3\), \([x^3y^3](1+x+x^2y^3)^3=6\) while \([xy](1+x+x^2y^3)=0\), excluding a quadratic congruence in that direction.
\end{example}

\section{Application to shifted Ap\'ery-like coefficients}\label{sec:applications}
In \cite[Section 6, equation (6.1)]{Gor}, Gorodetsky poses the problem of finding quadratic or cubic congruences for
\[
 D(n,h)=\CT\left(\Lambda^n x^h\right),\qquad
 D(p^rn,p^rh)\equiv D(p^{r-1}n,p^{r-1}h)\pmod{p^{kr}},
\]
where \(h\in\Z^d\) and \(\Lambda\) ranges over the Laurent polynomials of his Proposition 3.3.
If \(\Lambda=\pm x^{-u}\prod_i f_i\) for signed factors satisfying the hypotheses of Theorem \ref{thm:main}, the shifted coefficient is a coefficient of the product of the \(f_i^n\) at index \(nu-h\), times the global sign to the power \(n\). The global sign is allowed as one more constant factor. This gives the required comparison with \(k=2\) at odd primes, for all \(n\in\N,h\in\Z^d\). At the prime two it gives precision \(2r-1\).

Here is a compact identification of the applicable rows. Factorizations are those of \cite[Proposition 3.3]{Gor}; in rows with multiple representations we specify one by its numerator. The monomial denominator (and possible sign) is immaterial for the congruence. The displayed factors are all signed multiaffine, except for the indicated factor in F.

\begingroup
\small
\setlength{\tabcolsep}{5pt}
\begin{longtable}{@{}ll@{}}
\toprule
Sequence&Numerator of one representation in Proposition 3.3\\
\midrule
\endhead
A&\((x+1)(y+1)(x+y)\)\\
C&\((x+y+1)(xy+x+y)\)\\
D&\((x+1)(y+1)(x+y+1)\)\\
E&\((xy+x+y-1)(xy-x-y-1)\)\\
F&\((-x+y+1)(x-y+1)(x+y-1)\)\\
&\(\qquad{}\cdot(x+y+1)(x^2+y^2+1)\)\\
\(\delta\)&\((y-z+1)(-x+y+z)(x+z+1)(x+y-1)\)\\
\(\eta\)&\((zx+xy-yz-x-1)(xy+yz-zx-y-1)\)\\
&\(\qquad{}\cdot(yz+zx-xy-z-1)\)\\
\(\alpha\)&\((x+y+z+1)(xyz+xy+yz+zx)\)\\
\(\epsilon\)&\((x+1)(y+1)(z+1)(x+y+z+1)\)\\
\(\zeta\)&\((x+y+z)(x+y+z+xy+yz+zx+xyz)\)\\
\(\gamma\)&\((y+z)(x+1)(x+y+1)(x+y+z)\)\\
\(s_7\)&\((x-1)(y+1)(x+z)(y-x-z+1)\)\\
\(s_{10}\)&\((x+1)(y+1)(z+1)(xyz+1)\)\\
\bottomrule
\end{longtable}
\endgroup

For F, use \(h_i=2\) for the last factor in Corollary \ref{cor:cube}; hence the application covers all odd primes, but not 2 for this row. The other twelve rows are covered for every prime, with the binary precision described above. The displayed factorizations for B and \(s_{18}\) are not covered by this argument. We do not assert that every alternative representation in the table satisfies the sufficient condition. The result answers part of the shifted-coefficient question in a uniform way; several individual congruences were known previously, and other methods may give strictly stronger congruences in particular rows. No new claim on the scalar Ap\'ery-like sequences is intended.

\section{Limits of the precision}
Here are examples that distinguish the genuinely nonlinear problem from the linear case.
They also show that increasing the exponent uniformly by even one at the indicated heights would fail.
\begin{example}\label{ex:odd}
With \(f_1=x+y,\ f_2=-1+x+xy,\ b=(1,1)\) and unit powers, the coefficient is
\[
 B_N=\sum_{0\le t\le N/2}(-1)^t
 \binom Nt^2\binom{N-t}{t}.
\]
Indeed the counts of the constant and \(xy\) monomials in the second factor both equal the count \(t\) of \(x\) in the first factor. Thus \(B_1=1,\ B_3=-17,\ B_5=201\). In particular, \(B_5-B_1=200\) has valuation 2 at 5. Uniform precision \(p^{3r}\) cannot hold for the nonlinear class.
\end{example}
\begin{example}\label{ex:two}
With \(f_1=1+x,\ f_2=-y+xy,\ b=(1,1)\), the coefficient is
\[
 B_N=[x^N](x^2-1)^N.
\]
It equals zero for odd \(N\), and \((-1)^{N/2}\binom{N}{N/2}\) for even \(N\).
The values \(B_1=0,\ B_2=-2,\ B_4=6\) give \(B_2-B_1=-2\) and \(B_4-B_2=8\), showing the need for the one-bit loss at heights 1 and 2 in the signed theorem. The unsigned coefficient at scale one is \(U_1=2\).
\end{example}

The sharper linear congruence of Pineda Montoya \cite[Theorem B]{PinedaLinear} does not by itself prove Example \ref{ex:odd}: representation of that entire sequence as fixed signed linear margins with the same index dilation would force the false congruence modulo 125. This does not establish non-equivalence under every possible change of variables, but it does separate the two uniform assertions.

The same phenomenon occurs in Gorodetsky's proposed family itself. Let \(P\) be the numerator in the \(\eta\) row and \(C(N;a,b,c)=[x^ay^bz^c]P^N\).
Since \(P(x,y,0)=(xy-x-1)(xy-y-1)(-xy-1)\), its coefficients can be computed using only two variables. In particular
\[
 C(1;1,1,0)=0,\qquad C(5;5,5,0)=-50,
\]
and
\[
 C(2;4,2,0)=-2,\qquad C(4;8,4,0)=6.
\]
For a direct exact calculation of the first pair, substitute \(t=xy\) and expand the factors as \((t-1-x)^N(t-1-y)^N(-t-1)^N\).
The diagonal coefficient is
\[
 \sum_{j=0}^N\binom Nj^2[t^{N-j}]
 (t-1)^{2(N-j)}(-t-1)^N .
\]
The accompanying script evaluates this identity and independently extracts the four coefficients directly from the original product. The difference \(-50\) is divisible by \(25\) but not \(125\); the binary difference \(8\) is not divisible by \(16\). These small exact checks illustrate sharpness at the indicated heights, not at every prime and height.

\section{Formal verification and reproducibility}
The accompanying sources are standalone Lean modules using Mathlib. They verify the actual multivariate coefficient operations, not just a congruence for an informally related array. The main declarations in namespace \texttt{NonlinearCarry} are:
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Meaning\\
\midrule
\texttt{actual\_margins\_quadratic}&odd-prime general support\\
\texttt{actual\_margins\_two}&binary general support\\
\texttt{actual\_margins\_first\_two}&unsigned first step\\
\texttt{fullCube\_margins\_quadratic}&odd-prime Boolean cube\\
\texttt{fullCube\_margins\_two}&binary Boolean cube\\
\texttt{fullCube\_margins\_first\_two}&unsigned Boolean cube\\
\bottomrule
\end{tabular}
\end{center}
In the code the index is \(j=r-1\), the exponent is a function on a finite type, and the general support is represented by a common finite label type with a separate exponent map for each row. Mean rigidity is the explicit divisibility implication used in Definition 1. The cube declarations allow zero coefficients, so support subsets may differ arbitrarily across rows. The arbitrary support formulation in the paper allows distinct row label sets and integer (Laurent) exponents; these differences are dealt with in the written proof, not asserted as separately checked Lean declarations. The criterion in Proposition \ref{prop:lattice} and the literature application table are paper-based deductions, not mechanically certified instances. The examples \ref{ex:odd} and \ref{ex:two} have additional Lean coefficient checks.

The original 1456-line \texttt{NonlinearAllPrimes.lean} was checked with Lean 4.33.1, Mathlib commit \texttt{0df444a360eaa60ab8c11dca51a86af692955474}, and independently rechecked with \texttt{leanchecker --fresh} (exit 0). The 1458-line port \texttt{NonlinearAllPrimes436.lean} passed Lean 4.36.0 typechecking with Mathlib commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}; it uses the updated coefficient and valuation APIs. The 28 printed audits in each version and eight additional sharp-example audits list only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. No proof placeholders or custom axioms were used. Independent exact Python computations compare polynomial expansion with profile enumeration for 450 coefficients; 340 congruence checks at primes 2, 3 and 5 passed. A separate exact check for the \(\eta\) examples is included. Neither computation is required for the general proof.

\paragraph{Provenance.} The author directed an AI-assisted research project. OpenAI ChatGPT/Codex assisted with exploration, derivation, Lean code, independent arithmetic checks, literature search, manuscript drafting and proofreading. Lean kernel verification is distinguished from human review. No human verification or peer review of the mathematics is claimed. The source archive contains the two pinned Lean variants, auxiliary examples, reproducibility instructions, code and verification logs. Priority for the full geometric generalization has not been independently established.

\end{document}